\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Positive permanents of polystochastic arrays with diffuse mass},pdfauthor={Emma Vine},
  pdfsubject={Permanents and perfect matchings},
  pdfkeywords={Permanent, polystochastic array, perfect matching, parity, finite abelian group}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\ind}{\mathbf{1}}

\allowdisplaybreaks[1]
\newcommand{\la}{\lambda}
\newcommand{\cA}{\mathcal A}

\newcommand{\cH}{\mathcal H}
\newcommand{\cW}{\mathcal W}
\newcommand{\Z}{\mathbb Z}

\newcommand{\floor}[1]{\lfloor#1\rfloor}

\newcommand{\leanabstract}{The positivity, counting, spectral and noise estimates have been verified in Lean 4.}
\newcommand{\leansection}{%
\section*{Formal verification}

The accompanying proofs use Lean 4.36.0 and Mathlib 4.36.0.
The file \texttt{Challenge.lean} lists sixteen statements in
the namespace \texttt{PositivePermanents}. The file
\texttt{Solution.lean} imports their proofs. Diagonals are unordered sets of cells
with injective projections. In the uniform estimates the order
threshold precedes the choice of array or hypergraph.

The formal results include \cref{thm:diffuse,thm:dyadic}, both
counting bounds and the example at equality. The upper bound
in \cref{thm:dyadic} follows by taking $Q=2^t-1$ in
\texttt{bounded}, the statement of \cref{prop:bounded}.
In \cref{thm:spectral} Lean accepts any upper bound for
the centred correlation. For \cref{thm:noise} the code uses
suprema and an infimum without requiring attainment. It proves
the binomial identity, both approximations of \cref{lem:mix},
the two equivalences and both limits, as well as \eqref{eq:fine}.

Some intermediate estimates differ. For \cref{lem:correct}
the formal proof gives a direct lower bound of $|T|/2$ for the
growth of an aperiodic sum on adding a set $T$ of size at least
two. This suffices in place of the sharper \eqref{eq:kneser}.
In \cref{prop:min} the formal proof only needs $U(v)\le1024/n$
for the two-layer example at large orders. The verification
excludes these sharper intermediate estimates, the historical
comparisons and numerical thresholds for the order.
}

\begin{document}
\title[Positive permanents with diffuse mass]{Positive permanents of polystochastic arrays with diffuse mass}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\subjclass[2020]{Primary 15A15, 05C65. Secondary 05A16, 05B15, 11B13}
\keywords{Permanent, polystochastic array, perfect matching, parity, finite abelian group}
\begin{abstract}
Let $w$ be a nonnegative $d$-dimensional array of order $n$ whose
lines sum to one, with $d\ge3$ fixed. Suppose a fixed positive
fraction of its mass lies in entries of size at most $C/n$ for some
fixed $C$. If $n$ is odd or $d$ is even, then for all sufficiently
large $n$ the permanent is bounded above and below by positive
constant multiples of $(n!)^{d-1}/n^n$. This counts perfect matchings
in dense $d$-partite $d$-uniform hypergraphs with equal crossing
$(d-1)$-codegrees. If $d$ is odd
and $n=2^t m$ with $m$ odd and $t\ge1$ fixed, we obtain the same
bounds when the mean square of $nw$ is at most $2^t-\varepsilon$
for fixed $\varepsilon>0$. At $2^t$ the permanent can vanish.
We also give a spectral estimate and determine two thresholds for
mixing with the uniform array.
\leanabstract
\end{abstract}
\maketitle
\section{Introduction}

A \emph{polystochastic array} of dimension $d$ and order $n$ is a
function $w\colon[n]^d\to[0,\infty)$ with sum one on each line
parallel to a coordinate axis. A diagonal of size $k$ is a set of $k$
cells whose projections on the $d$ coordinates all have size $k$.
Write $P_k(w)$ for the sum over such diagonals of the product of
their entries. The permanent is $P_n(w)$. The uniform array $J$ has
entries $1/n$ and permanent $B_{n,d}=(n!)^{d-1}/n^n$. We write
\[
 U(w)=P_n(w)/B_{n,d},\qquad \mu(e)=w(e)/n^{d-1}.
\]
Thus $\mu$ is a probability on the cells. Throughout, $d\ge3$ is
fixed and the order tends to infinity.

Taranenko conjectured that $P_n(w)>0$ when $d$ is even and also when
$n$ is odd \cite[Conjectures 2 and 3]{Survey}. We prove a quantitative
form of these conjectures under a condition on part of the mass.

\begin{theorem}\label{thm:diffuse}
Fix $C,\alpha>0$. Suppose
\begin{equation}\label{eq:light}
              \mu\{e:nw(e)\le C\}\ge\alpha .
\end{equation}
Then $U(w)\le C/\alpha+o(1)$. If $d$ is even or $n$ is odd, there
is a constant $c=c(d,C,\alpha)>0$ such that $U(w)\ge c$ for all
sufficiently large $n$. Both bounds are uniform over $w$.
\end{theorem}

The remaining mass can lie on entries of order one. Zeros are
allowed anywhere. On the other hand, a Latin square gives a
three-dimensional zero-one array by putting a one at $(i,j,L(i,j))$.
For $n>C$ its mass in \eqref{eq:light} is zero. Thus
\cref{thm:diffuse} does not settle Ryser's conjecture on transversals
in Latin squares of odd order.

For example, consider a $d$-partite $d$-uniform hypergraph with $n$
vertices per part. By codegrees we mean the numbers of extensions
of a choice of one vertex from each of $d-1$ distinct parts. If all
codegrees are $r\ge\gamma n$ for fixed $\gamma>0$, then in the
parities of the lower bound the number of perfect matchings is
\begin{equation}\label{eq:matchings}
          \Theta_{d,\gamma}\big((n!)^{d-1}(r/n)^n\big).
\end{equation}
In fact the ratio to the expression inside the parentheses is $U(w)$
for $w$ equal to $1/r$ on the edges and zero elsewhere. Every entry
is at most $1/(\gamma n)$.

\subsection{The cost of a parity obstruction}
Let $\E_0$ denote the uniform average over the $n^d$ cells. Write
\[
 \kappa(w)=\frac{\sum_e w(e)^2}{n^{d-1}},\qquad
 R_2(w)=\E_0(nw)^2=n\kappa(w).
\]
Here $1/n\le\kappa(w)\le1$. In the remaining parities the power of
two dividing $n$ determines an exact boundary for the second moment.

\begin{theorem}\label{thm:dyadic}
Fix an integer $t\ge1$ and $\eps>0$. Let $n=2^t m$ with $m$ odd. If
$R_2(w)\le2^t-\eps$, then
\[
          c(d,t,\eps)\le U(w)\le 2^t-1+o(1)
\]
for a positive constant $c(d,t,\eps)$ and all sufficiently large $n$.
In odd dimension, at every such order there is a polystochastic
array with $R_2(w)=2^t$ and $U(w)=0$.
\end{theorem}

For the hypergraph above $R_2(w)=n/r$. Thus \eqref{eq:matchings}
holds in every dimension when $r/n\ge 2^{-t}+\eta$ for a fixed
$\eta>0$, with constants depending on $d,t,\eta$. For odd $d$ the
example at equality $r/n=2^{-t}$ has no perfect matching.
The gap from the boundary and $t$ are fixed in the positive result.

\subsection{How the bounds arise}
The permanent admits a decomposition into terms indexed by
stationary points of a multilinear form \cite{Arrays}. A single term
can have size comparable with $B_{n,d}$, and there can be order $n$
terms. The error in the formula for the maximum in \cite{Arrays}
is too large on the scale of a single term. In
\cref{sec:directions} we return to the estimates before summation.
This also gives a spectral test for $U(w)$ to be close to its
central term.

The cells in \eqref{eq:light} limit the number of significant terms.
We show in \cref{sec:reduction} that they can be indexed, to any
required accuracy, by the characters of a group of bounded order.
Their sum is governed by the probability that a sum of independent
group elements takes one prescribed value. Its probability could
in principle be arbitrarily small. The main step,
\cref{sec:correction}, shows that in this case some quotient of
order $q$ must have $q\mid n$, $q$ even, and both $d$ and $n/q$ odd.
In particular $q$ must contain the entire power of two dividing $n$.
This contradicts the bound on the number of terms in
\cref{thm:dyadic}. We give the deductions and the example in
\cref{sec:consequences}.

In \cref{sec:noise} we allow the diffuse fraction to tend to zero in
a specific way, by requiring $w\ge\delta/n$ throughout. For $\delta>0$
every diagonal already has positive weight. We ask how large $\delta$
must be for deviations from the central term to vanish uniformly.
Deficits disappear when $n\delta\to\infty$. To control both signs the
necessary and sufficient condition is $n\delta-\log n\to\infty$.

\subsection{Related results}
For order four, Perezhogin, Potapov, Taranenko and Vladimirov
\cite{PPTV} determined the zero sets in odd dimensions and proved
positivity in even dimensions. Taranenko \cite{Three} determined
the extrema at order three. The obstruction by a cyclic sum is
classical \cite{CW}. For $t=1$ the support in \cref{thm:dyadic}
is the parity construction of \cite[Example 4]{Survey} and
\cite[Example 1]{AGS}. It is the equal-halves case of the
construction in the proof of \cite[Lemma 10]{KO}. For $d=3$,
Barvinok and Samorodnitsky \cite[Section 1.4]{BS} give this example
with weights divided by $n$, crediting a discussion with Jeff Kahn.
For $d=3$ and general $t$, the obstruction is also the absence
of a balanced diagonal in the cyclic frequency square with
multiplicity $m$ \cite[Theorem 15]{CM}. Our contribution at this
boundary is the uniform lower bound for weighted arrays a fixed
distance below it.

For a finite abelian group, Eberhard \cite[Theorems 1.3 and 1.4]{E}
counts ordered tuples of $d\ge3$ bijections with prescribed pointwise
sum and compatible total. For an arbitrary finite group $G$,
Eberhard, Manners and Mrazovi\'c \cite[Theorem 1.7]{EMM} count
triples of bijections with prescribed pointwise product $f$ when
$\prod_i f(i)=\prod_{x\in G}x$ in the abelianization of $G$.

Barvinok and Samorodnitsky \cite{BS} estimated partition functions
for perfect matchings up to polynomial factors under bounded ratios
of positive weights. For multipartite hypergraphs with all codegrees
above $(1/2+\eps)n$, Ferber, Hardiman and Mond
\cite[Corollary 3.6]{FHM} gave a counting lower bound with a
subexponential loss. Hou and Zhang \cite[Theorem 1.6]{HZ} obtained
resolutions in a regular setting above the half-density threshold.
Equality of the codegrees in \eqref{eq:matchings} is important. It
gives independent uniform projections of $\mu$ on every proper
subset of the coordinates, even at small positive density.

We owe two ideas to the work of OpenAI Codex for Cinna Davis's
project \cite{DavisMany,DavisCorrection} on odd Latin squares
without transversals. One is to multiply and round at two scales
where the number of directions has stopped growing. The other
is to pass to a quotient by periods, prove divisibility from
fractional label counts, and use Hall's theorem to balance the
labels. The correction result in \cite{DavisCorrection} finds
a bounded matching with a prescribed sum in a labelled Latin
square. Here we need a uniform positive probability for a sum of
independent variables in a weighted problem. We group low-probability
events before applying the addition theorem. The line sums then
control the error in the fractional counts in all $d$ parts.

\section{An estimate for each direction}\label{sec:directions}

Write $X_i$ for the $i$th copy of $[n]$, call its elements letters,
and identify a cell $e$ with a set of $d$ letters. For complex
functions on $X_i$ use the uniform probability norm and inner
product $\ip{f}{g}=\E\ov f g$. For a tuple $u=(u_1,\ldots,u_d)$ write
$u_v=u_i(v)$ for $v\in X_i$. Put
\[
 \Lambda(u)=\E_\mu\prod_{v\in e}u_v,\qquad
 A(w)=\begin{cases}\exp(-\kappa(w)/2)&d=3,\\1&d\ge4.\end{cases}
\]
Every proper subset of the coordinates under $\mu$ is independent
and uniform, by summing on a line. Cauchy--Schwarz on two complementary
nonempty subsets yields $|\Lambda(u)|\le\prod_i\norm{u_i}_2$.
Call a tuple unit if $\norm{u_i}_2=1$ for each $i$.
For $n\ge2$ let $\sigma(w)$ be the largest $|\Lambda(u)|$ on unit
tuples with $\E u_i=0$ for every $i$.

\begin{theorem}\label{thm:spectral}
Uniformly over polystochastic arrays,
\begin{equation}\label{eq:spectral}
       U(w)=A(w)+O_d\big(n^{-1}+n\exp(-n(1-\sigma(w)))\big).
\end{equation}
In particular $P_n(w)=0$ implies $n(1-\sigma(w))\le\log n+O_d(1)$.
For fixed $\eps>0$, if $R_2(w)\le2-\eps$ then
$U(w)=1+O_{d,\eps}(1/n)$.
\end{theorem}

For Latin squares, Eberhard, Manners and Mrazovi\'c
\cite[Theorem 1.2]{Quasi} obtain the main term $e^{-1/2}$ under a
spectral condition on an operator on pairs. Our hypothesis in
\eqref{eq:spectral} concerns one multilinear form. It can allow
$\sigma(w)$ to approach one. In particular the estimate is useful
also for some arrays with no diffuse mass.

\subsection{Local estimates from the full-size expansion}
We record the inputs from \cite{Arrays}, including their
normalization. A unit tuple is stationary if
\begin{equation}\label{eq:stationary}
 \E_\mu\left[\prod_{z\in e\setminus\{v\}}u_z\ \middle|\ v\in e\right]
                 =\la\ov{u_v}\qquad\text{for every letter }v
\end{equation}
for some real $\la>0$. Then $\Lambda(u)=\la$. Write
\[
 X(u)=n(1-\la),\qquad W(u)=\la^n\prod_v\ov{u_v}.
\]
In each part the geometric mean of the moduli is at most one, so
$|W(u)|\le e^{-X(u)}$.

By \cite[Proposition 2.1 and Appendix A]{Arrays} there is a family
$\cA$ of at most $2n$ stationary tuples, including the constant
tuple $\ind$. For a fixed $F=F(d)\ge1$ it has the following
properties. We may choose the small fixed cutoffs used below as
in that paper. Put $\cA(K)=\{u\in\cA:X(u)\le K\}$.
\begin{enumerate}
\item Every member satisfies $\la\ge3/4$, $|u_v|\le1/\la$ and
$\sum_{v\in X_i}\big||u_v|^2-1\big|\le8X(u)$ for every $i$.
Each $u\ne\ind$ is centred in every part.
\item Distinct $u,u'\in\cA$ have $|\ip{u_i}{u'_i}|\le1/4$ in
each part. For $u,u'\in\cA(K)$ this is at most $FK/n$ whenever
$0\le K\le n/F$.
\item If $|f_v|=1$ throughout and $n(1-|\Lambda(f)|)\le K\le n/F$,
some $u\in\cA(K)$ satisfies
$\min_{|\gamma|=1}\sum_{v\in X_i}|u_v-\gamma f_v|^2\le FK$
in every part.
\end{enumerate}
All the cutoffs $K$ use the same family.

To specify the terms of the expansion, take Euclidean variables
$z_i\in\C^{X_i}$, let $L(z)=n^{d/2}\Lambda(z)$ and
$T(z)=\prod_v(\sqrt n\,z_v)$. Use the coefficient pairing
$[P,T]=\sum_\nu\nu!\,P_\nu\ov{T_\nu}/(n!)^d$ on polynomials of
degree $n$ in each part. Extracting the squarefree coefficient gives
$U(w)=[L^n,T]$, since every full diagonal has $n!$ orders. For a small
fixed $a>0$, let $\Pi_u$ retain in each part degrees at most
$\floor{an}$ perpendicular to the unit vector $u_i/\sqrt n$.
The localization lemma \cite[Lemma B.1]{Arrays} gives, for some
$b>0$ depending only on $d$ and the cutoffs,
\begin{equation}\label{eq:sectors}
 U(w)=\sum_{u\in\cA} S(u)+O_d(e^{-bn}),\qquad
               S(u)=[\Pi_u L^n,T].
\end{equation}

\begin{lemma}\label[lemma]{lem:pointwise}
With these choices, uniformly in $w$ and $u\in\cA$,
\begin{align}
 S(u)&= A(w)W(u)+o(1),\qquad S(\ind)=A(w)+O_d(1/n),\label{eq:center}\\
 |S(u)|&\le C_d\big(e^{-X(u)}+n^{-2}\big).\label{eq:decay}
\end{align}
\end{lemma}

\begin{proof}
We detail how to use the estimates of \cite[Appendices C--E]{Arrays}
at full size. The first estimate in \eqref{eq:center} is the last
calculation in Appendix C for $d\ge4$ and the isolated pairs
calculation in Appendix D for $d=3$. In the latter calculation
the surviving contribution at order $2r$ for bounded $r$ and
$X(u)$ is $(-\kappa/2)^r W(u)/r!+o(1)$.
The geometric tail there is uniform in $u$.
At the centre the second calculation of Appendix D gives the
error $O(1/n)$ for the sum of all orders, including at full size.
For $d\ge4$, Appendix E bounds the central tail from order four
by $O_d(n^{6-2d})$. At orders one, two and three the contributions
are zero, $O_d(n^{3-d})$ and $O_d(n^{5-2d})$ respectively, by the
formulas there with $k=n$. The restriction $k<n$ in the partial
diagonal theorem of \cite{Arrays} is used to bound the sum
\emph{away} from the centre.

For \eqref{eq:decay} write $X=X(u)$ and expand $L^n$ according to
the number $j$ of factors using a perpendicular component. Order zero
gives $W(u)$. At $j>0$, set $\beta^2=j/n$ and $\tau=1-\la$.
There are no unused letters to supply extra factors. We spell out
the bound from \cite[(C.3)--(C.5)]{Arrays} before the geometric
estimate there. For a fixed choice of the active parts in each of
the $j$ factors, the bound for reading one word and the bound for
exposing its rows give
\[
  \binom nj \la^{n-j}
    C_d^j \exp(dH\beta X)\,\beta^{2j} H^{-j/6}.
\]
Indeed the former charges $\beta+\big||u_v|^2-1\big|$ for each
letter occurring once, and the latter bounds the integral of
their product against the absolute row measures. This is the case
$h=0$, $N=j$ of those bounds. Absorb the at most $2^{dj}$ choices
of active parts and $\binom nj\beta^{2j}\le e^j$ into $C_d^j$.

Each of the $j$ active factors uses at least one perpendicular
component. Thus $j\le d\floor{an}$ for the terms retained by $\Pi_u$.
Choose $H_0\ge1$ with $C_d H_0^{-1/6}\le1/4$. Take the cutoffs in
\cite[Appendices A--C]{Arrays} so that $H_0\sqrt{da}\le 1/(32d)$ and
$H_0\sqrt{2\tau}\le1$. Use $H=H_0$ for $j\ge H_0$, and $H=1$
otherwise. This gives
\[
 |S_j(u)|\ll_d 4^{-j}\la^{n-j}\exp(dH\sqrt{j/n}\,X).
\]
In particular the last two factors together are at most $e^{-X/2}$
by decreasing $a$ if necessary. When $X\ge\sqrt n$ this is
$O(n^{-2})$. When $X\le\sqrt n$, keep the power $\la^{n-j}$.
For $n\ge16$ we have $\tau\le1/4$, so the logarithm of the last
two factors is at most
\[
 -X+j\tau+dH_0\sqrt j
 \ \le\ -X+(dH_0)^2+j/2 .
\]
As $e^{1/2}<2$, summing over $j$ gives \eqref{eq:decay}.
\end{proof}

\begin{proof}[Proof of \cref{thm:spectral}]
Off the centre $\la\le\sigma(w)$. Sum \eqref{eq:decay} over the
at most $2n$ such terms and use \eqref{eq:sectors} and
\eqref{eq:center}. Since $A(w)\ge e^{-1/2}$, a zero requires
$n\exp(-n(1-\sigma(w)))$ bounded below by a positive constant.
For a centred unit tuple,
\[
 |\Lambda(u)|=\left|\E_0(nw(e)-1)\prod_{v\in e}u_v\right|
       \le \sqrt{R_2(w)-1}.
\]
If $R_2(w)\le2-\eps$, this leaves a fixed gap from one. Also
$\kappa=O(1/n)$, so $A(w)=1+O(1/n)$.
\end{proof}

\section{Reduction to a bounded group}\label{sec:reduction}

A single proposition will imply both results in the introduction.
In it, $R_2(v)=\E_0(nv)^2$ is defined even for subarrays whose
line sums need not be constant.

\begin{proposition}\label[proposition]{prop:bounded}
Fix $\alpha,D>0$ and an integer $Q\ge0$ with $D<Q+1$. Suppose
there exists a function $0\le v\le w$ such that
\begin{equation}\label{eq:witness}
           \beta=\E_0(nv)\ge\alpha,\qquad R_2(v)\le D\beta^2.
\end{equation}
Then $U(w)\le Q+o(1)$. Moreover, $U(w)$ is bounded below by
a positive constant depending only on $d,\alpha,D,Q$ at all
sufficiently large orders satisfying, for all positive integers $q,m$,
\begin{equation}\label{eq:safe}
 n=qm,\quad 1\le q\le Q
 \quad\Longrightarrow\quad
 d\text{ is even, or }q\text{ is odd, or }m\text{ is even}.
\end{equation}
\end{proposition}

\begin{lemma}\label[lemma]{lem:few}
Under \eqref{eq:witness} there is a fixed $s>0$ depending only on
$d,\alpha,D,Q$ with $|\cA(sn)|\le Q$. Consequently,
\begin{equation}\label{eq:finite}
           U(w)=A(w)\sum_{u\in\cA(sn)}W(u)+o(1)
\end{equation}
uniformly over the arrays in \cref{prop:bounded}.
\end{lemma}

\begin{proof}
For $u\in\cA(sn)$ put $f_u(e)=\prod_{z\in e}u_z$.
Under the uniform measure on cells these functions have norm one.
For distinct members the absolute inner product is at most $(Fs)^d$
when $s\le 1/F$. Since $|f_u|\le(1-s)^{-d}$, we have
\[
 \Re\E_0[nv f_u]\ge 1-s-(1-\beta)(1-s)^{-d}
 \ge \beta r(s),\qquad
 r(s)=1-\frac{s+(1-s)^{-d}-1}{\alpha}.
\]
Take $s$ so small that $r(s)>0$ and
$(Q+1)(r(s)^2-D(Fs)^d)>D$. If $k=|\cA(sn)|$, Cauchy--Schwarz
applied to the sum of the $f_u$ gives
\[
                 (k\beta r(s))^2\le D\beta^2\big(k+k^2(Fs)^d\big),
\]
whence $k\le Q$. In \eqref{eq:sectors} the discarded terms cost
$O_d(n e^{-sn}+1/n)$ by \eqref{eq:decay}. Apply \eqref{eq:center}
to the at most $Q$ remaining terms.
\end{proof}

Since $0<A(w)\le1$ and $|W(u)|\le1$, this proves the upper bound.
It also shows that $Q\ge1$ whenever the hypotheses hold for a
sufficiently large order. We now explain how to rule out cancellation.

\subsection{Two cutoffs of the same size}
Let $G$ be a finite abelian group, written additively. Given labels
$a_i\colon X_i\to G$, put
\[
 \Delta_e=\sum_i a_i(x_i),\qquad
 B=\sum_i\sum_{x\in X_i}a_i(x),\qquad
 p_z=\Prob_\mu(\Delta_e\ne0\mid z\in e).
\]
Here $B$ is the sum of the defects $\Delta_e$ in any full diagonal.
For a set $E$ of letters define $Y$ as a sum of independent variables.
For each $z\in E$ include a copy of $\Delta_e$ sampled conditionally
on $z\in e$. For each cell disjoint from $E$ include $\Delta_e$ with
probability $t_e=n\mu(e)$ and zero otherwise. The independence refers
to this auxiliary sum alone. Since $d\ge3$, $t_e\le1/n$.

\begin{lemma}\label[lemma]{lem:read}
Fix $K\ge1$ and $Q\ge1$. There are constants $K'\ge K$ and $M\ge1$
depending only on $d,K,Q$ with the following property. For all
sufficiently large $n$, if $\cA(K)=\cA(K')$ and $|\cA(K)|\le Q$,
there are labels in an abelian group $G$ of order $|\cA(K)|$ with
\begin{equation}\label{eq:labels}
 n\Prob_\mu(\Delta_e\ne0)\le M,\qquad
 \left|\sum_{x\in X_i}\chi(a_i(x))\right|\le M
          \quad(i\in[d],\ \chi\ne1).
\end{equation}
For $E=\{z:p_z>n^{-1/4}\}$ the resulting law satisfies
\begin{equation}\label{eq:prob}
             \sum_{u\in\cA(K)} W(u)=|G|\Prob(Y=B)+o(1).
\end{equation}
The error is uniform with $d,K,Q$ fixed.
\end{lemma}

\begin{proof}
Use the distance
\[
  \rho(u,f)=\max_i\min_{|\gamma|=1}
       \left(\sum_{x\in X_i}|u_i(x)-\gamma f_i(x)|^2\right)^{1/2}.
\]
It satisfies the triangle inequality and is unchanged by multiplying
both tuples by the same phases at each letter. Distinct members
of $\cA$ are separated by at least $\sqrt n$.
For a tuple of phases $f$ put
$D(f)=n\E_\mu|\prod_{z\in e}f_z-1|^2$. Then
$n(1-|\Lambda(f)|)\le D(f)/2$ and
$D(fg)\le2D(f)+2D(g)$.

For $u\in\cA(K)$ let $\phi_u$ be its phases, using one at a zero.
We have $\sum_z|u_z-\phi_{u,z}|=O_d(K)$ by the first family
property. As $|u_z|\le2$, telescoping the products and using the
uniform marginals gives $D(\phi_u)\le P$ for a constant $P=P(d,K)$.
Also $\rho(u,\phi_u)=O_{d,K}(1)$. Choose $K'\ge\max(K,2P)$.
The third property and the equality of the two sets assign
$\phi_u\phi_v$ a member $u+v$ of $\cA(K)$ at bounded distance.
Such a member is unique by separation for sufficiently large $n$.
Both bracketings of a triple have bounded distance from the product
of the three phase tuples, so the operation is associative.
The constant tuple is the identity. Rounding $\ov{\phi_u}$ gives
an inverse by the same distance argument. Thus $\cH=\cA(K)$ is
an abelian group. This is the bounded-size case of the rounding
argument in \cite[Section 4]{Arrays}.

Take $G=\widehat{\cH}$ and write $\chi_u$ for evaluation at $u$ on
$G$. In one part, suppress the part index and choose phases
$\gamma_{u,v}$ such that
\[
    \sum_x|\phi_{u+v}(x)-\gamma_{u,v}\phi_u(x)\phi_v(x)|^2=O_{d,K}(1).
\]
Choose $x_0$ minimizing the sum of the squared errors over $u,v$.
Then $f_x(u)=\phi_u(x)\ov{\phi_u(x_0)}$ satisfies
$\sum_{x,u,v}|f_x(u+v)-f_x(u)f_x(v)|^2=O_{d,K,Q}(1)$.
For a phase function $f$ on $\cH$, Parseval gives
\[
 \E_{u,v}|f(u+v)-f(u)f(v)|^2
  =\sum_{\psi\in G}|\widehat f(\psi)|^2\E_u|\psi(u)-f(u)|^2
\]
with normalized Fourier coefficients. The weights on the right sum
to one. Choosing a minimizing character $a_i(x)$ for each $x$ and
repeating in all parts gives, for each $u$,
\begin{equation}\label{eq:phase}
    \rho\big(u,(\chi_u\circ a_i)_i\big)=O_{d,K,Q}(1).
\end{equation}

The bounded costs of $\phi_u$ and \eqref{eq:phase} give phases
$\xi_u$ with $\E_\mu|\xi_u\chi_u(\Delta_e)-1|^2=O_{d,K,Q}(1/n)$.
Indeed the mean square cost of replacing a factor of a product of
phases is its mean square error in the corresponding part.
Choose a cell minimizing the sum of these errors over $u$, and
subtract its defect from all labels in the first part. This leaves
\eqref{eq:phase} unchanged. By the triangle inequality and character
orthogonality the new labels satisfy
\[
 2|G|\Prob_\mu(\Delta_e\ne0)
     =\E_\mu\sum_u|\chi_u(\Delta_e)-1|^2=O_{d,K,Q}(1/n).
\]
For $\chi\ne1$, the means $m_i=\E_x\chi(a_i(x))$ are $O(n^{-1/2})$
by centring and \eqref{eq:phase}. Independence in the other parts
gives
\[
       \left|m_i-\prod_{j\ne i}\ov{m_j}\right|
                         \le2\Prob_\mu(\Delta_e\ne0).
\]
Since $d\ge3$, $m_i=O(1/n)$. This proves \eqref{eq:labels}.

We now use the single-character assertion of
\cite[Lemma 5.1]{Arrays}. For a stationary tuple with $\la\ge3/4$
and $|u_z|\le2$, the bounded cost in \eqref{eq:labels} and the
bounded distance in \eqref{eq:phase} give
\[
               W(u)=\ov{\chi_u(B)}\,\E\chi_u(Y)+o(1).
\]
This assertion of that lemma is independent of its hypothesis
on the size of the permanent. Its exceptional set is precisely
$E$ above, of size $O_{d,K,Q}(n^{1/4})$ since
$\sum_z p_z=dn\Prob_\mu(\Delta_e\ne0)$. The conjugation accounts
for the prescribed total. The $\chi_u$ run through all characters of
$G$, so summing the at most $Q$ estimates gives \eqref{eq:prob}.
\end{proof}

\section{Correcting the total of the labels}\label{sec:correction}

We prove the probability bound for an arbitrary set $E$ in the
definition of $Y$. The important point is uniformity in the number
and sizes of the individual probabilities.

\begin{lemma}\label[lemma]{lem:correct}
Fix an integer $Q\ge1$ and a real $M\ge1$. There is $\eta=\eta(d,Q,M)>0$ with the
following property for all sufficiently large $n$. Suppose
$|G|\le Q$ and \eqref{eq:labels} holds. If $\Prob(Y=B)<\eta$, some
quotient $H$ of $G$ of order $q\ge2$ satisfies
\begin{equation}\label{eq:forced}
       n=qm,\qquad dm\sum_{y\in H}y\ne0 \quad\text{in }H .
\end{equation}
In particular $q$ is even and $d,m$ are odd.
\end{lemma}

\begin{proof}
Write $Y=\sum_{j\in J_0}Y_j$ for the independent variables specified
above. Their total probability of taking nonzero values is at most
$M_0=(d+1)M$. Indeed the sum for letters is at most
$\sum_z p_z\le dM$ and that for cells at most
$n\Prob_\mu(\Delta_e\ne0)\le M$.

\subsection*{A gap in the probabilities}
Fix an integer $L\ge 2M_0+Q$. Starting with $\alpha_0=1/Q$, perform
$Q$ steps. Given $\alpha_i$, choose $\tau_i>0$ small enough that,
with $\delta_i=Q\tau_i$,
\begin{equation}\label{eq:tiny}
  3Q\delta_i<1/2,\qquad (L+1)\delta_i<\alpha_i,\qquad
                   (6Q+L)\delta_i<1/(2Q).
\end{equation}
Choose $0<\alpha_{i+1}<\alpha_i$ such that
$Q\alpha_{i+1}<\tau_i^{L+1}$. These choices depend only on $Q,L$.
Take $\eta=\alpha_Q$ and take $n$ sufficiently large that
$1/n\le\min_i\tau_i$.

The sets $\{y:\Prob(Y=y)\ge\alpha_i\}$ are nested and the first is
nonempty. Two consecutive sets are equal. Write $S$ for their
common value and $\alpha,\tau,\delta$ for the parameters at the
earlier step. Since $\Prob(Y=B)<\eta$, $B\notin S$.
Pass to $H=G/\{h:S+h=S\}$ of order $q$ and project all labels and
variables. Keep the same set of letters $E$ and use the same
notation for the images. The set $S$ in
$H$ is nonempty and proper, has no nonzero period, and still omits
$B$, since the original $S$ was a union of cosets. On $S$ the
point probabilities are at least $\alpha$ and off $S$ they are less
than $\tau^{L+1}$. The bounds in \eqref{eq:labels} persist, as a
nontrivial character of $H$ pulls back to a nontrivial character of
$G$. Projection can only reduce the probabilities of nonzero values.

\subsection*{Grouping small probabilities}
For a block $I$ of indices let $T_I$ consist of the values of
$\sum_{j\in I}Y_j$ of probability at least $\tau$. For any partition
into $\ell\le L+1$ blocks we have
\begin{equation}\label{eq:blocks}
                   S=T_{I_1}+\cdots+T_{I_\ell}.
\end{equation}
Indeed, a sum on the right has probability at least
$\tau^\ell\ge\tau^{L+1}$. Conversely the probability that some
block falls outside its set is at most $\ell q\tau<\alpha$.
Thus every element of $S$ has a representation.
Kneser's addition theorem \cite[Theorem 1]{DeVos} gives
\begin{equation}\label{eq:kneser}
       \sum_{a=1}^\ell(|T_{I_a}|-1)\le |S|-1\le q-2 .
\end{equation}
Every partial sum is aperiodic since a period would persist in $S$.
In particular at most $q-2$ blocks have two or more choices and the
sum of the cardinalities of their choice sets is at most $2(q-2)$.

Write $b_j=\Prob(Y_j\ne0)$ and $F=\{j:b_j>\delta\}$.
At most $2M_0$ indices have $b_j>1/2$. For
$\delta<b_j\le1/2$ the singleton block $\{j\}$ has both zero
and a nonzero choice. There are fewer than $q$ such indices, since
we could isolate any $q$ and take the rest as one block in
\eqref{eq:kneser}. Thus $|F|\le L$. All members of $F$ are letters
in $E$, since a cell variable is nonzero with probability at most $1/n$.

We claim
\begin{equation}\label{eq:rest}
                       \sum_{j\notin F} b_j<3Q\delta .
\end{equation}
Otherwise we can form $q$ disjoint blocks outside $F$ with sums
$u=\sum_{j\in I}b_j$ between $2\delta$ and $3\delta$, adding terms
until reaching $2\delta$ each time. In each block all variables
vanish with probability at least $1-u$. The probability of exactly
one nonzero term is at least $\sum_{j\in I}b_j(1-u)=u(1-u)>\delta$.
Thus each such block has at least two choices, again contradicting
\eqref{eq:kneser}. This proves \eqref{eq:rest}. It implies
\begin{equation}\label{eq:residual}
 n\Prob_\mu(\Delta_e\ne0,\ e\cap F=\varnothing)<3Q\delta.
\end{equation}
Indeed cells avoiding $E$ are counted in the cell variables and
the others on the left are covered by letters of $E\setminus F$.
When the letters of $F$ are isolated in \eqref{eq:blocks}, the
remaining block has zero as a choice, by \eqref{eq:rest}. Hence
every sum of choices for $F$ belongs to $S$. An empty block here
or above contributes just $\{0\}$.

\subsection*{Fractional counts}
Temporarily replace the label $a_z$ of each $z\in F$ by $a_z-Y_z$,
where $a_z$ denotes $a_i(z)$ for $z\in X_i$. All other labels
stay fixed. We show that the expected count of every $y\in H$ in
each part differs from $n/q$ by at most
\begin{equation}\label{eq:error}
             6Q\delta+(M^2+2L^2+2LM)/n .
\end{equation}
Fix a part $i$ and a nontrivial character $\chi$ of $H$. Write
$g(e)=\chi(a_i(x_i))$ and
$h(e)=\chi(a_i(x_i)-\Delta_e)=\prod_{j\ne i}\ov{\chi(a_j(x_j))}$.
The expected character sum in this part is
\[
  n\E_\mu\big[g+\ind_{\{x_i\in F\}}(h-g)\big]
     = n\E_\mu h+n\E_\mu\big[\ind_{\{x_i\notin F\}}(g-h)\big].
\]
The first term has modulus at most $M^2/n$, by independence of
the other $d-1\ge2$ coordinates, \eqref{eq:labels} and $n\ge M$.

Cells avoiding $F$ cost at most $6Q\delta$ in the second term,
by \eqref{eq:residual}. On the other cells replace the indicator
there by $\sum_{z\in F\setminus X_i}\ind_{\{z\in e\}}$. If
$r=|e\cap F|\ge1$, the sum exceeds the indicator by $r-1$,
at most the number of ordered pairs of distinct letters of $F$
in $e$. Each pair occurs with probability at most $1/n^2$.
Since $|g-h|\le2$, the error is at most $2L^2/n$. For a single $z\in F\setminus X_i$,
\[
  n\E_\mu[\ind_{\{z\in e\}}(g-h)]=\E_\mu[g-h\mid z\in e].
\]
The conditional mean of $g$ has modulus at most $M/n$.
For $h$, one coordinate is fixed and the other $d-2\ge1$
coordinates in its product are conditionally independent uniform.
The same bound holds. Summing the contributions and using Fourier
inversion gives \eqref{eq:error}.

For $z\in F$ allow only labels in $a_z-T_{\{z\}}$, moving the
discarded probability onto any allowed label. Elsewhere allow just
the original label. This changes an expected count by at most
$L\delta$. By \eqref{eq:tiny} and \eqref{eq:error}, for all
sufficiently large $n$ each expected count now differs from $n/q$
by strictly less than $1/q$.

\subsection*{Integral counts}
If $q\nmid n$, every integer is at distance at least $1/q$ from
$n/q$. Each value in every part must therefore occur in an allowed
set of size at least two, since otherwise its count is deterministic.
The sum of the sizes of these nonsingleton sets is then at least
$dq$, contradicting the bound $2(q-2)$ from \eqref{eq:kneser}.
Thus $n=qm$.

In one part take a set $V$ of letters and let $T$ be the union of
their allowed labels. The expected number of labels in $T$ is at
least $|V|$ and at most $m|T|$ plus an error strictly less than one.
Consequently $|V|\le m|T|$. Hall's theorem \cite{Hall}, with $m$
copies of each label, gives a choice in this part using every label
exactly $m$ times. Do this in every part. The corrected total is
$dm\sum_{y\in H}y$. If it were zero, the defects chosen for $F$
would sum to $B$, which would put $B$ in $S$. This proves
\eqref{eq:forced}.

Finally, pairing elements with their inverses shows that the group
sum is killed by two and is zero for odd $q$. More precisely it is
nonzero exactly when $H$ has a unique involution. The elements killed
by two form a vector space over $\mathbb F_2$, and their sum is zero
unless its dimension is one. This proves the last assertion.
\end{proof}

\section{Proof of the bounds}\label{sec:consequences}

\begin{proof}[Proof of \cref{prop:bounded}]
By \cref{lem:few} it remains to bound the real part of the sum
in \eqref{eq:finite} below under \eqref{eq:safe}. Assume $Q\ge1$.
For any fixed $K\ge1$ obtain $K'$ and $M$ from \cref{lem:read}
and then $\eta>0$ from \cref{lem:correct}. Choose a new cutoff
$K^+>K$, at least $K'$, with $Qe^{-K^+}\le\eta/4$.
If $\cA(K)=\cA(K^+)$ and $K^+\le sn$, then \cref{lem:read}
applies at $K$. Condition \eqref{eq:safe} rules out
\eqref{eq:forced}, as $q\le |G|\le Q$. Hence for sufficiently large
$n$,
\[
 \Re\sum_{u\in\cA(K)} W(u)\ge |G|\eta-\eta/2\ge\eta/2 .
\]
The remaining terms up to $sn$ have total modulus at most
$Qe^{-K^+}$.

Start at $K=1$ and repeat the choice of $K^+$ a total of $Q$ times.
Each choice uses the probability bound for the \emph{preceding}
cutoff. All these cutoffs are fixed before $n$ and $w$ are chosen.
Take $n$ so large that they lie below $sn$ and all the estimates
hold simultaneously. The cardinalities start at one or more and
end at most $Q$, so two consecutive sets coincide. The minimum
of the finitely many $\eta/4$ is a uniform positive lower bound
for the real part in \eqref{eq:finite}. Since $A(w)\ge e^{-1/2}$,
this proves the proposition.
\end{proof}

\begin{proof}[Proof of \cref{thm:diffuse}]
Take $v=w\ind_{\{nw\le C\}}$ and $\beta=\E_0(nv)$. By
\eqref{eq:light}, $\beta\ge\alpha$ and
$R_2(v)\le C\beta\le (C/\alpha)\beta^2$. Apply
\cref{prop:bounded} with $D=C/\alpha$ and $Q=\floor D$.
If $d$ is even or $n$ is odd, \eqref{eq:safe} holds automatically.
\end{proof}

\begin{proof}[Proof of \cref{thm:dyadic}]
Take $v=w$, $\alpha=1$, $D=2^t-\min(\eps,1)$ and $Q=2^t-1$.
Any divisor $q$ of $n$ with odd quotient is divisible by $2^t$.
Thus \eqref{eq:safe} holds, giving both bounds.

For sharpness let $d$ be odd and take $q=2^t$. Label each part by
$\Z/q\Z$ with $m$ letters of each label. Put weight $1/m$ on
cells whose labels sum to zero and zero elsewhere. Every line
has $m$ positive entries, so the array is polystochastic and
$R_2=n/m=q$. In a full diagonal the sum of all labels is
\[
        dm\sum_{y\in\Z/q\Z}y=dm(q/2)=q/2\ne0 \quad\text{in }\Z/q\Z.
\]
It cannot be supported on the positive entries.
\end{proof}

\begin{remark}
For equal codegrees with $r/n\ge1/2+\eta$, \cref{thm:spectral}
improves the ratio in \eqref{eq:matchings} to
$1+O_{d,\eta}(1/n)$ in every parity, since $R_2=n/r$ then has a
fixed gap below two. In particular for $n\equiv2\pmod4$ this
short proof reaches the same boundary.
\end{remark}

\section{Mixing with the uniform array}\label{sec:noise}

For $0\le\delta\le1$ let $\cW(\delta)$ consist of polystochastic
arrays $W$ with $W(e)\ge\delta/n$ at every cell. Write
\[
 \begin{split}
 D_n(\delta)&=\sup_{W\in\cW(\delta)}|U(W)-A(W)|,\\
 D_n^-(\delta)&=\sup_{W\in\cW(\delta)}(A(W)-U(W))_+,\qquad
 m_n(\delta)=\inf_{W\in\cW(\delta)} U(W).
 \end{split}
\]
Here $x_+=\max(x,0)$. These extrema are attained since $\cW(\delta)$
is compact and contains $J$. Set $a_3=e^{-1/2}$ and $a_d=1$ for
$d\ge4$. For convenience record the maximum from
\cite[Theorem 1.3]{Arrays} in our normalization,
\begin{equation}\label{eq:max}
 \frac1n\max_w U(w)=\tau_{d,n}+o(1),\qquad
 \tau_{d,n}=
 \begin{cases}
  e^{-1/4}/2& d=3,\ n\equiv2\pmod4,\\
  1/2& d\ge5\text{ odd},\ n\equiv2\pmod4,\\
  a_d&\text{otherwise}.
 \end{cases}
\end{equation}
The maximum is over all polystochastic arrays.

\begin{theorem}\label{thm:noise}
Let $\delta=\delta_n\in[0,1]$ be any sequence. Then
\begin{align*}
 D_n(\delta)\longrightarrow0
    &\quad\Longleftrightarrow\quad n\delta-\log n\longrightarrow+\infty,\\
 D_n^-(\delta)\longrightarrow0
    &\quad\Longleftrightarrow\quad n\delta\longrightarrow+\infty .
\end{align*}
If $n\delta-\log n\to t\in\R$ then
$D_n(\delta)=\tau_{d,n}e^{-t}+o(1)$.
If $n\delta\to c\in[0,\infty)$ then
$m_n(\delta)\to a_d(1-e^{-c})$.
\end{theorem}

The centre $A(W)$ depends on the observed array in dimension three.
In particular $D_n$ in the transition window measures the largest
deviation from the corresponding centre. For a particular family
of arrays the deviation can vanish at smaller values of $\delta$.

\subsection{The binomial identity}
Put $\rho=1-\delta$ and $w_\rho=\rho w+(1-\rho)J$. Every member
of $\cW(\delta)$ has this form. For $\rho>0$ subtract the floor
$\delta/n$ and divide by $\rho$, as in the interpolation in
\cite[proof of Theorem 1]{Local}. At $\rho=0$ the only choice is $J$.
For $0\le k\le n$ define
\[
  U_k(w)=\frac{k!\, n^k P_k(w)}{(n)_k^d},\quad
  (n)_k=\frac{n!}{(n-k)!},\qquad
  g_w(x)=\begin{cases} e^{-\kappa(w)x^2/2}&d=3,\\1&d\ge4.\end{cases}
\]
In particular $U_n=U$, $U_k(J)=1$ and $g_w(1)=A(w)$.

\begin{lemma}\label[lemma]{lem:mix}
For every $0\le m\le n$,
\begin{equation}\label{eq:binom}
 U_m(w_\rho)=\sum_{k=0}^m\binom mk\rho^k(1-\rho)^{m-k}U_k(w).
\end{equation}
The identity holds for any real array and real $\rho$. For
polystochastic $w$ and $0\le\rho\le1$, put $p=\rho^n$ and
$h_n=n^{1-d/2}$. Uniformly in $w,\rho$,
\begin{align}
 U(w_\rho)&=pU(w)+(1-p)A(w_\rho)+O_d((1-p)h_n),\label{eq:profile}\\
 U(w_\rho)&=pU(w)+g_w(\rho)-pA(w)+O_d((1-p)h_n).\label{eq:profile2}
\end{align}
\end{lemma}

\begin{proof}
Equation \eqref{eq:binom} is the weighted form of the complementary
board identity of Alayont and Krzywonos \cite[(2)]{AK}. Their
identity on zero-one arrays extends by multiaffinity in the
individual entries. Directly, fix the $k$ cells whose terms come
from $w$ in the product for an $m$-diagonal. There are
$\binom{n-k}{m-k}^d((m-k)!)^{d-1}$ extensions of their diagonal,
obtained by choosing the unused letters and matching them to the
first part. Each extension contributes the factor
$\rho^k((1-\rho)/n)^{m-k}$ times the product on those $k$ cells.
Normalizing gives \eqref{eq:binom}.

Take $m=n$ and let $K$ be binomial with parameters $n,\rho$.
By \cite[Theorem 1.4]{Arrays}, $U_k(w)=g_w(k/n)+O_d(h_n)$
uniformly for $0\le k<n$. Keeping $K=n$ separate gives
\[
 U(w_\rho)=pU(w)+\E g_w(K/n)-pA(w)+O_d((1-p)h_n).
\]
In dimension three $|g_w''|\le1$ on $[0,1]$, so the difference
between $\E g_w(K/n)$ and $g_w(\rho)$ is at most
$\rho(1-\rho)/(2n)\le(1-p)/(2n)$ by Taylor's theorem.
In higher dimensions it is zero. This proves \eqref{eq:profile2}.
To obtain \eqref{eq:profile}, observe that
\[
       \kappa(w_\rho)=\rho^2\kappa(w)+(1-\rho^2)/n.
\]
Only dimension three needs consideration. Then
$|g_w(\rho)-A(w_\rho)|\le (1-\rho^2)/(2n)$, and
$p|A(w_\rho)-A(w)|\le p(1-\rho)\le (1-p)/n$
by summing the geometric series. The errors retain the factor $1-p$
all the way to $\rho=1$.
\end{proof}

\subsection{Small values in every parity}
For later use put
\[
 b_{d,n}(\rho)=\begin{cases}
  \exp(-(\rho^2+(1-\rho^2)/n)/2)&d=3,\\
  1&d\ge4 .
 \end{cases}
\]
Since $\kappa(w)\le1$, we have $A(w_\rho)\ge b_{d,n}(\rho)\ge a_d$.

\begin{proposition}\label[proposition]{prop:min}
For odd $d$ and even $n$, uniformly in $0\le\delta\le1$,
\begin{equation}\label{eq:fine}
       m_n(\delta)=(1-p)b_{d,n}(\rho)+O_d((1-p)h_n).
\end{equation}
In every parity there are polystochastic arrays $v=v_n$ with
$\kappa(v)\to1$ and $U(v)\to0$.
\end{proposition}

\begin{proof}
The lower bound in \eqref{eq:fine} follows from \eqref{eq:profile}
and $U(w)\ge0$. Use the group $\Z/n\Z$ in each part, with each
label used once. Let $T_j$ be the indicator of the cells with
sum $j$. When $d$ is odd and $n$ even, $U(T_0)=0$ by the sum of
the labels, and $\kappa(T_0)=1$. Take $v=T_0$ and use
\eqref{eq:profile} with $w=v$ for the matching upper bound.

In the other parities we vary the weights in Taranenko's two-layer
construction \cite[Proposition 4]{Survey}. Put
$v=(1-\xi)T_0+\xi T_1$ with $\xi=n^{-1/2}$ and $n\ge4$.
Every full diagonal supported on these two layers uses a multiple
of $n$ cells in $T_1$, since the total label sum is zero.
Thus
\[
 U(v)=(1-\xi)^nU(T_0)+\xi^n U(T_1),\qquad
 \kappa(v)=(1-\xi)^2+\xi^2 .
\]
By \eqref{eq:max}, $U(v)=O_d(n e^{-\sqrt n})$.
The unequal weights make $\kappa(v)\to1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:noise}]
Write $M_n=\max_w U(w)$. Subtract $A(w_\rho)$ in
\eqref{eq:profile}, and for the lower bound take $w$ attaining $M_n$.
For a constant $C_d$ we get
\begin{equation}\label{eq:bracket}
 p(M_n-1)-C_d h_n\le D_n(\delta)\le p(M_n+1)+C_d h_n .
\end{equation}
For $D_n^-$, \eqref{eq:profile} gives the upper bound $p+C_dh_n$.
Taking $w=v$ from \cref{prop:min} gives the lower bound
$p(a_d-U(v))-C_d h_n$. Thus the two convergence conditions are
equivalent respectively to $np\to0$ and $p\to0$, by \eqref{eq:max}.

For completeness let $x=n\delta$. Since $p\le e^{-x}$, the
corresponding conditions on $x$ suffice. On any subsequence
with $x-\log n$ bounded above, $\delta=O((\log n)/n)$ and
$\log p=-x+O(x^2/n)=-x+o(1)$. This proves both converses, since
a subsequence with bounded $x$ also satisfies this estimate.
For $x-\log n\to t$ we obtain $np\to e^{-t}$, giving the assertion
on $D_n$ by \eqref{eq:bracket} and \eqref{eq:max}.

Finally, if $x\to c$ then $p\to e^{-c}$ and $\rho\to1$.
For all $w$, \eqref{eq:profile} bounds $U(w_\rho)$ below by
$(1-p)a_d-O_d((1-p)h_n)$. For $w=v$ we have
$\kappa(v_\rho)\to1$ and $U(v)\to0$, so the bound is sharp
up to $o(1)$. This proves the asserted limit for the minimum.
\end{proof}

\leansection
\section*{Use of artificial intelligence}

The author directed the project and selected the question and results.
Astra 6.3, used through Codex, developed the original arguments.
Astra 6.3 also developed the finite correction argument and the
bounds for the two noise thresholds, wrote the manuscript and
the Lean proofs, and checked references. Separate sessions of the same model
reviewed the arguments and the manuscript and audited the formal
statements.
Claude Opus 5.6 (Anthropic) was used for a further literature
search, a last check of the formal statements and small edits of the
text. No human expert has reviewed the proofs.

\end{document}